\pdftrailerid{}
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs}
\usepackage[letterpaper,margin=1.1in]{geometry}
\usepackage{graphicx}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks]{hyperref}
\newcommand{\papertitle}{When stationary transition probabilities certify an autonomous quantum clock}
\newcommand{\byline}{Mark Gladden - Astra 6.2}
\hypersetup{pdftitle={When stationary transition probabilities certify an autonomous quantum clock},pdfauthor={Mark Gladden - Astra 6.2}}
\hypersetup{pdfsubject={Mathematical physics: pure quantum state trajectories},pdfkeywords={autonomous quantum dynamics; transition probabilities; Bargmann invariants; projective unitary symmetry; coherent states; spectral factorization; temporal bandwidth}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}\newtheorem{example}[theorem]{Example}
\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}\newcommand{\T}{\mathbb T}
\newcommand{\tr}{\operatorname{tr}}\newcommand{\aut}{\mathrm{aut}}\newcommand{\op}{\mathrm{op}}
\newcommand{\arx}[1]{\mbox{\href{https://arxiv.org/abs/#1}{arXiv:#1}}}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\papabstract}{When do the transition probabilities of a single pure-state trajectory imply that a time-independent Hamiltonian generates it? For a continuous trajectory on the real line with finite-dimensional state span, dependence of every pair probability on elapsed time alone is necessary and sufficient. In infinite dimension, two bosonic modes at mean total occupation \(1/4\) can reproduce the pair probabilities of an autonomous clock at all times without following any autonomous orbit. We quantify the distinction for \(2\pi\)-periodic projectors of temporal Fourier degree at most \(L\). If a complex three-state overlap changes by at least a fixed \(b\), with \(0<b<2e^{-1}\sin(1/2)\), the infimum of the pair-stationarity defect is \(\exp[-\Theta(L\log L)]\) as \(L\) grows. The order is unchanged if every ray must be orthogonal to the ray at lag \(\pi/4\). The same order holds for a fixed lower bound on the uniform trace-norm distance to every autonomous orbit, in a corresponding range. A deformation in the complex lag plane controls overlap winding even when real-lag probabilities vanish. Rounding the resulting Gram matrix gives a comparison Hamiltonian on the original state span.}
\title{\papertitle}
\author{\byline\\[-1pt]{\small EQP.ai research laboratory}}
\date{}
\begin{document}
\maketitle
\begin{abstract}\papabstract\end{abstract}

\section{What elapsed time does and does not determine}
An autonomous clock might place a qubit on the equator of the Bloch sphere. If the angular speed is one, a projection of the state prepared at \(s\) onto the ray at \(t\) succeeds with probability \(\cos^2((t-s)/2)\). Changing the common origin of the two times has no effect. In the converse experiment neither the Hamiltonian nor the complex state overlaps are given. One observes a single curve of rays and tests the dependence of its transition probabilities on the clock origin. Can the curve itself have been generated by a fixed Hamiltonian?

Write \(P_t\) for the rank-one orthogonal projector of the prepared ray in a complex Hilbert space, and \(S\) for the closed complex span of the rays. The two natural observables are
\begin{equation}\label{eq:KB}
 K(s,t)=\tr(P_sP_t),\qquad B(r,s,t)=\tr(P_rP_sP_t).
\end{equation}
For unit lifts with inner product conjugate-linear in its first argument these are \(\abs{\langle\psi_s,\psi_t\rangle}^2\) and the product of the overlaps around the ordered triangle \(r,s,t,r\). In particular,
\begin{equation}\label{eq:mod} \abs{B(r,s,t)}^2=K(r,s)K(s,t)K(t,r).\end{equation}
Both are independent of all lift phases. Unlike \(K\), \(B\) contains an oriented phase. For a cyclic permutation \(C\) oriented so that its expectation on the three copies is \(B\), the observables \((C+C^*)/2\) and \((C-C^*)/(2i)\) give its real and imaginary parts \cite{OBG}.

In finite dimension the converse holds exactly, even without periodicity (Theorem~\ref{thm:exact}). Translating all times first produces an orthogonal action on the \emph{operators}. A constant-modulus property of finite exponential sums then promotes preservation of pair probabilities to preservation of complex triangles. Only at that point do we obtain a unitary action on the states. Section~\ref{sec:cor} treats an observation interval, connected parameter groups, and a stationary law consistent with every triple of samples but with no global pure-state realization.

The finite-dimensional hypothesis has content even for very low energy. Section~\ref{sec:opt} constructs a two-mode coherent clock whose pair probabilities are \emph{identical} to those of an autonomous clock but whose complex triangle changes by
\[
 b_* = 2e^{-1}\sin(1/2) \simeq 0.35274159845 .
\]
Its finite truncations remain far from any autonomous orbit, although their pair defects fall factorially. To quantify the converse, we use the Fourier bandwidth of the \emph{projectors}, not the number of orbitals or an experimental sample count. Sections~\ref{sec:quant}--\ref{sec:orbit} obtain a universal stability estimate without a positive lower bound on visibility. The crucial point is to vary a lag in the complex plane to control a winding number, even when real lags have exact zeros. Section~\ref{sec:sharp} compares the estimates with a truncated optical clock tagged by a qubit enforcing an orthogonal partner at every time.

\paragraph{Related results.}
The transition-probability symmetries in Wigner-type theorems act on all rays, including in the nonbijective version \cite{Geher}. Quantitative almost-symmetries of the full state space also have a dimension-dependent stability theory \cite{CW}. Neither setup gives such a global map from its restriction to a single trajectory. Translation-invariant kernels and Hilbertian screw functions \cite{KK} explain the real Gram action used below, but that action on matrices need not a priori be unitary conjugation. Finite frames can be compared by cyclic projective invariants \cite{ChW}, and the triangle invariant describes the geometry of parametrized pure states \cite{AP}. Here such complex invariants are not assumed known or stationary. On the quantitative side, a rank-deficient spectral factorization theorem \cite{EL} supplies a polynomial lift, for which we include a short direct proof. Scalar Fourier magnitudes can admit reflected-root ambiguities \cite{BP}. Our control uses a normalized \emph{two-variable} overlap rather than an individual magnitude spectrum.

\section{Exact rigidity on the real line}\label{sec:exact}
\begin{theorem}\label{thm:exact}
Let \(t\mapsto P_t\) be a continuous curve on \(\R\) with \(\dim S<\infty\). Then \(K(s+h,t+h)=K(s,t)\) for every \(s,t,h\in\R\) if and only if there exists a Hermitian \(H\) on \(S\) for which
\[
 P_t=e^{-itH}P_0 e^{itH}\qquad(t\in\R).
\]
\end{theorem}
\begin{proof}
Unitary conjugation preserves the pair traces, so suppose the pair identity holds. In the real space \(V=\mathrm{span}_{\R}\{P_t:t\in\R\}\) of self-adjoint operators, give matrices inner product \(\tr(AB)\). For any finite linear combination, its squared Hilbert--Schmidt norm is the quadratic form of the corresponding matrix of \(K\) values. Every relation among the \(P_t\) is therefore a relation after translation by \(h\), and the assignment \(T_h P_t=P_{t+h}\) extends linearly and isometrically to \(V\). It is onto, with inverse \(T_{-h}\). The group law holds on generators, and checking continuity on a finite basis drawn from the curve proves continuity of \(h\mapsto T_h\). A continuous real orthogonal one-parameter group in finite dimension is the exponential of a skew-symmetric matrix. After complexification and diagonalization, every entry of \(P_t=T_tP_0\) is thus a finite sum of exponentials with real frequencies.

Fix \(r,s,t\). The function \(f(h)=B(r+h,s+h,t+h)\) is a finite exponential sum of constant modulus by \eqref{eq:mod}. In any such nonzero sum \(\sum_j c_j e^{i\omega_j h}\), collect the distinct frequencies with nonzero coefficients. If the largest and smallest are different, their difference occurs exactly once in the squared modulus, with a nonzero coefficient. Linear independence of real-frequency exponentials rules this out. Hence \(f\) vanishes or has a single frequency.

For nearby \(r,s,t\), the conclusion is stronger. For unit rays
\(\norm{P_v-P_w}_{\op}=\sqrt{1-K(v,w)}\), as one sees on their span of dimension at most two. Replacing the second and third projectors successively by the first gives
\[
 \abs{f(h)-1}\le \sqrt{1-K(r,s)}+\sqrt{1-K(r,t)} .
\]
Indeed \(\abs{\tr(PAB)}\le\norm A_{\op}\norm B_{\op}\) for a rank-one projector \(P\). The estimate is uniform in \(h\), and is less than \(1/2\) on a neighborhood of any diagonal triple. A nonconstant single-frequency term describes a full circle about zero, which cannot stay in that disk about one. Thus \(f(h)=f(0)\) there. At each fixed \(h\), the triple difference is real analytic on the connected space \(\R^3\), since all matrix entries are finite exponential sums. Its vanishing on an open set implies its vanishing everywhere, including at triples with zero overlaps.

Choose unit \(v_0\in\operatorname{ran}P_0\) and \(v_h\in\operatorname{ran}P_h\). Triple invariance gives
\[
 \langle P_s v_0,P_t v_0\rangle
 = B(0,s,t)=B(h,s+h,t+h)
 =\langle P_{s+h}v_h,P_{t+h}v_h\rangle .
\]
As \(K(0,t)\) is real analytic and equals one at \(t=0\), its nonzero set is dense. There \(P_t v_0\) spans the actual ray \(P_t\). By continuity and finite dimension these vectors together span \(S\). The same conclusion holds on the translated side. Gram equality now gives a unitary \(U_h\) sending \(P_t v_0\) to \(P_{t+h} v_h\). It shifts every ray, first on the dense set and then on all of \(\R\).

Any two implementing unitaries differ by one preserving each ray. The fixed rays of a unitary lie in the disjoint projectivizations of its finitely many eigenspaces. These closed sets are separated, so the connected ray curve belongs to just one. Its span is \(S\), giving uniqueness up to a scalar. Hence \(h\mapsto[U_h]\) is a homomorphism to \(PU(S)\). It is continuous: if \(h_n\to h\), compactness gives convergent subsequences of the classes, and every limit implements the shift by \(h\) by continuity of the projectors. Uniqueness identifies this limit. A continuous one-parameter subgroup of the finite-dimensional Lie group \(PU(S)\) exponentiates a Lie algebra element. Lift the latter to a skew-Hermitian matrix \(-iH\); its exponential gives the required conjugations.
\end{proof}
The assertion is one of existence on \(S\). It does not identify interactions in the apparatus that prepared the rays or specify an action on the orthogonal complement.

\section{Intervals, parameter groups and compatibility of pair data}\label{sec:cor}
\begin{corollary}\label{cor:int}
Let \(I\subset\R\) be a nonempty open interval and let the hypotheses of Theorem~\ref{thm:exact} hold there, with the identity required whenever \(s,t,s+h,t+h\in I\). For each \(t_0\in I\) there is \(H=H^*\) on \(S\) such that \(P_t=e^{-i(t-t_0)H}P_{t_0}e^{i(t-t_0)H}\) on \(I\).
\end{corollary}
\begin{proof}
For open subintervals of equal finite length, the pair Gram ranks and hence the dimensions of the real projector spans agree by translation. As length decreases these dimensions are nonincreasing integers and attain a common minimum for all sufficiently short lengths. Two such short intervals with open overlap have equal spans: each contains a still smaller interval in the overlap with that same dimension. Chaining overlapping short intervals throughout \(I\) shows that every open subinterval spans \(V=\mathrm{span}_{\R}\{P_t:t\in I\}\). Fix a neighborhood of zero of shifts small enough that there is an open subinterval whose translates by the shifts and their small sums remain in \(I\). For each such \(h\), define \(T_h\) on the generators in \(I\cap(I-h)\) by \(P_t\mapsto P_{t+h}\). This overlap and its translate both span \(V\), so the Gram argument makes \(T_h\) a unique orthogonal map. A fixed basis supported in a common interior subinterval shows continuity near zero. Where \(h,k,h+k\) are sufficiently small, the equality \(T_hT_k=T_{h+k}\) follows on an interval where all three times are available.

A continuous local one-parameter group in a matrix Lie group extends as \(e^{hA}\) for \(A\) in its Lie algebra (equivalently subdivide shifts into sufficiently small parts and use the local group law). Subdivision within \(I\) gives \(P_t=e^{(t-t_0)A}P_{t_0}\), where the exponential acts on \(V\). Continue this expression to \(\R\). The identities \(P^2=P\) and \(\tr P=1\) continue real analytically, and the continued matrices are self-adjoint because \(V\) is real self-adjoint. Their pairs are stationary by orthogonality of \(e^{hA}\). They act on \(S\), so the line theorem gives the claim.
\end{proof}
An interval here supplies exact data for a continuum of comparisons, not merely an arbitrarily chosen finite record.

\begin{proposition}\label{prop:G}
Let \(G\) be a connected finite-dimensional Lie group and let \(g\mapsto P_g\) be continuous with finite-dimensional state span \(S\). If all pair traces are invariant under simultaneous left translation, there is a continuous homomorphism \(\pi:G\to PU(S)\) such that \(P_g=\pi(g)P_e\pi(g)^*\), with any unitary representative on the right. For \(G=\R^n\) the action admits commuting Hermitian generators.
\end{proposition}
\begin{proof}
The real Gram construction gives a continuous orthogonal representation \(T\) of \(G\) on \(V\), and \(P_g=T_gP_e\). Such a homomorphism between finite-dimensional Lie groups is real analytic. Fix a Lie algebra element \(X\), and translate any triple by \(\exp(uX)\). Since \(T_{\exp(uX)}=\exp(u\,dT(X))\), its triangle along \(u\) is again a finite exponential sum of constant modulus. For triples in a neighborhood of the identity diagonal the same distance estimate as in the line proof is uniform in \(u\), giving invariance. For each \(u\), analyticity on the connected space \(G^3\) propagates this to every triple. Exponentials generate the connected group, so every left translation preserves complex triangles.

The anchor argument now uses \(e\) and \(h\): \(K(e,g)\) is analytic, nonzero near \(e\), and its nonzero set is dense. The Gram vectors \(P_gv_e\) and \(P_{hg}v_h\) implement each left translation. Connectedness and compactness give uniqueness and continuity of its projective class just as before. For \(\R^n\), lift the images of its coordinate Lie algebra elements to skew-Hermitian matrices. Their commutators project to zero and are scalar. The trace of every finite matrix commutator vanishes, hence the scalars vanish. The commuting lifted generators exponentiate to the required action.
\end{proof}
In particular, pull a finite-orbital rank-one band back to its momentum covering space \(\R^n\). If all pair probabilities are translation invariant, a unit lift of the band can be chosen as \(e^{-i\sum k_j H_j}\psi_0\). The local curvature is proportional to the imaginary part of the covariance of \(H_i,H_j\), which vanishes because these Hermitian matrices commute. Thus the Berry curvature vanishes pointwise. This conclusion concerns stationarity of \emph{all} pair data; it is not deduced from the local quantum metric. Related classifications of bands impose holomorphic hypotheses \cite{MO} or closure of a projected-density algebra \cite{WS}.

\begin{samepage}\begin{corollary}\label{cor:law}
A stationary law \(K(s,t)=k(t-s)\) is realized by a continuous pure clock of finite-dimensional state span if and only if there are finitely many distinct real numbers \(E_j\) and positive \(p_j\) summing to one such that
\[
 k(u)=\left|\sum_j p_j e^{-iE_ju}\right|^2.
\]
\end{corollary}\end{samepage}
\begin{proof}
Theorem~\ref{thm:exact} and spectral resolution give the squared norms \(p_j\) of the occupied energy components. Conversely take diagonal \(H\) with these energies and initial components \(\sqrt{p_j}\).
\end{proof}

\begin{example}[Every three times are compatible, but not the entire record]\label{ex:three}
Set \(k(u)=\tfrac34+\tfrac18(\cos u+\cos 3u)\). Any three times admit pure qubit rays with the required pairs. Indeed \(2k(t-s)-1=v(s)\cdot v(t)\) for the unit vectors
\[
 v(t)=\big(1/\sqrt 2,\ \tfrac12\cos t,\ \tfrac12\sin t,\ \tfrac12\cos(3t),\ \tfrac12\sin(3t)\big).
\]
Any chosen three vectors span a real space of dimension at most three. Embed it isometrically into \(\R^3\) and take the resulting Bloch vectors. The embedding may depend on the triple.

There is no global pure-state realization even in an arbitrary Hilbert space. Any such realization would automatically be continuous since \(k(0)=1\) and \(\norm{P_s-P_t}_{\op}=\sqrt{1-k(t-s)}\). The kernel \(K\) has finite Gram rank (constant and four real harmonics). Thus the Hilbert--Schmidt span of putative projectors has a finite basis consisting of sampled projectors; the sum of their ranges contains every ray. Apply Corollary~\ref{cor:law}. All nonzero energy differences appear with strictly positive coefficients. The positive gaps would have to be precisely \(1,3\). Two distinct energies supply only one gap. For three ordered distinct energies, the adjacent gaps and their sum would all have to belong to \(\{1,3\}\), which is impossible.
\end{example}
The connected time domain also matters. At integer times cycle through the four tetrahedral vertices on the qubit Bloch sphere. The pair values are one for equal vertices and \(1/3\) otherwise, invariant under the shift. The four-cycle is odd, so its unique orthogonal action on the three-dimensional tetrahedron has determinant \(-1\) (restrict the permutation representation to the sum-zero subspace). A qubit unitary induces a proper rotation. No unitary implements this shift.

\section{An optical boundary to the exact theorem}\label{sec:opt}
For \(r>0\) write \(u(t)=(\cos t,\sin t)\), \(w(t)=(\cos 2t,\sin 2t)\). Consider two normalized two-mode coherent states with displacement curves
\[
 \alpha(t)=r\big(u(t)+i w(t)\big),\qquad
 \beta(t)=r(e^{-it},e^{-2it}).
\]
The second clock is generated by the number operator \(N_1+2N_2\); both have time-independent mean total occupation \(\mu=2r^2\). For coherent states the complex overlap is
\[
 G(s,t)=\exp\!\left[-\tfrac12(\norm{\alpha(s)}^2+\norm{\alpha(t)}^2)
                       +\alpha(s)^*\alpha(t)\right].
\]
This follows at once by summing the two exponential series for the number-state coefficients. Its squared modulus is the exponential of minus the squared Euclidean distance between the displacements. The phase of its cyclic product is the sum of the imaginary cross terms around the triangle. This is the flat-space area formula; Berceanu obtains a related geometric phase formula on compact Hermitian symmetric spaces \cite{Ber}. For either clock one gets precisely
\[
 K(s,t)=\exp\big[-r^2(4-2\cos(t-s)-2\cos(2(t-s)))\big].
\]
For the first clock, the imaginary part of the cross term is \(r^2[u(s)\cdot w(t)-w(s)\cdot u(t)]\). At \(T=(0,\pi/2,\pi)\) its sum around the triangle is \(-4r^2\); the sum of the real exponents is \(-8r^2\). Translation by \(\pi\) reverses \(u\) and leaves \(w\) unchanged. Thus
\begin{equation}\label{eq:optB}
 B(T)=e^{-8r^2-4ir^2},\qquad B(T+\pi)=e^{-8r^2+4ir^2}.
\end{equation}
Take \(r^2=1/8\). The absolute change is \(b_*\), at mean occupation \(1/4\) at every time. Even a single common unitary implementing this shift would preserve both complex triangles. No autonomous Hamiltonian on the full Fock space can generate the first ray curve, irrespective of its action on other coherent states. In particular the comparison is between exact analytic trajectories, not states matched only at selected sample times. Figure~\ref{fig:opt} separates the common pair law from the shifting triangle phase.

\begin{figure}[!htb]\centering
\includegraphics[width=.98\linewidth]{figures/01-optical.pdf}
\caption{Two coherent clocks at mean total occupation \(1/4\). \textbf{A:} The same analytic elapsed-time law holds for both \(\alpha\) and the autonomous clock \(\beta\). \textbf{B:} For \(\alpha\), the triangles at \(T=(0,\pi/2,\pi)\) and \(T+\pi\) have the same modulus but different phase. The vertical segment has length \(b_*=2e^{-1}\sin(1/2)\), from \eqref{eq:optB}.}\label{fig:opt}
\end{figure}

\subsection{Truncation, normalization and a uniform all-times bound}
Cut off both-mode total occupation at \(N\) and normalize the projection of the first state. Since the total number is Poisson of mean \(\mu\), the lost squared norm is the origin-independent
\[
 p_N=e^{-\mu}\sum_{j>N}\frac{\mu^j}{j!},\qquad
 G_N(s,t)=\frac{\sum_{j=0}^N(\alpha(s)^*\alpha(t))^j/j!}
                  {\sum_{j=0}^N\mu^j/j!}.
\]
Cauchy--Schwarz bounds the discarded cross term by \(p_N\). Subtracting \(G\) after normalizing the retained part shows that
\(\sup\abs{G_N-G}\le 2p_N/(1-p_N)\). For any curve define its defects
\begin{align}
 \delta=\Delta_2(P)&=\sup_{s,t,h}\,\abs{K(s+h,t+h)-K(s,t)},\label{eq:deltas}\\
 \Delta_3(P)&=\sup_{r,s,t,h}\,\abs{B(r+h,s+h,t+h)-B(r,s,t)}.\nonumber
\end{align}
Taking squared moduli costs at most twice the overlap error, since \(\big||u|^2-|v|^2\big|\le 2|u-v|\) on the unit disk. Comparing the two origins costs a further factor of two. A triangle product of three unit-disk numbers costs at most three times the overlap error by telescoping. At \(\mu=1/4\) this yields
\begin{equation}\label{eq:tail}
 \delta_N\le\frac{8p_N}{1-p_N},\qquad
 \abs{\abs{B_N(T+\pi)-B_N(T)}-b_*}\le\frac{12p_N}{1-p_N}.
\end{equation}
The retained amplitudes are proportional to
\(\alpha_1(t)^j\alpha_2(t)^k/\sqrt{j!k!}\), \(j+k\le N\). Their common normalization is constant. They use ket frequencies between \(-2N\) and \(2N\), so the ray span has dimension at most \(4N+1\), whereas the cutoff space has dimension \((N+1)(N+2)/2\). Projector degrees are at most \(4N\). Already at \(N=9\) a span of at most \(37\) has all-times pair defect below \(1.68\cdot 10^{-12}\) while its observed triangle drift exceeds \(0.3527\). No optimization over a finite time grid is used for the pair bound.

A triangle also gives a direct obstruction to uniform approximation. Let \(d_{\aut}(P)\) denote
\begin{equation}\label{eq:distance}
 \inf_{H=H^*,\,Q_0}\ \sup_{t\in\R}\,
   \norm{P_t-e^{-itH}Q_0 e^{itH}}_1 ,
\end{equation}
with \(H\) on \(S\), \(Q_0\) rank one there and \(\norm{\cdot}_1\) the \emph{full} trace norm. No bandwidth or periodicity is imposed on the comparison curve. For any autonomous \(Q\), replacing one projector at a time bounds \(\abs{B_P-B_Q}\) by \(3\sup_t\norm{P_t-Q_t}_1\), since the other factors have operator norm at most one. The comparison triangle is translation invariant, hence
\begin{equation}\label{eq:six} d_{\aut}(P)\ge \Delta_3(P)/6.\end{equation}
The same lower bound holds even if a larger common ambient space is allowed for \(Q\).

\section{Bandwidth and overlap control across zero visibility}\label{sec:quant}
Identify \(\T=\{z:\abs z=1\}\) with times modulo \(2\pi\), \(z=e^{it}\), and write \(P(z)=P_t\). A bandwidth bound \(L\ge1\) means the matrix entries of \(P\) have only harmonics \(-L,\ldots,L\). This definition is basis independent. Indeed trigonometric interpolation at \(2L+1\) distinct equally spaced times represents every \(P(z)\) by a scalar linear combination of the sampled matrices, first entrywise and then as operators. In an arbitrary ambient Hilbert space the sum of the sampled ranges therefore contains every state. We may work in their finite-dimensional span and improve the bound on \(\dim S\) below.

\begin{lemma}[Polynomial lift]\label{lem:lift}
There are \(v_0,\ldots,v_L\in S\) with \(\psi(z)=\sum_{j=0}^L v_j z^j\) of norm one on \(\T\) such that \(P(z)=\psi(z)\psi(z)^*\) there. In particular \(\dim S\le L+1\).
\end{lemma}
\begin{proof}
Theorem~1 of \cite{EL} gives a polynomial factor of the actual Fourier order for a positive semidefinite matrix polynomial of constant almost-everywhere rank. Here that rank is one, and taking the trace normalizes the factor on the circle. Here is a direct proof. Take a nonzero column of \(z^L P(z)\) and divide by the polynomial greatest common divisor of its entries, obtaining a primitive polynomial vector \(u\). All two-by-two minors of \(P\) vanish as Laurent identities, since they vanish on the circle. Away from the finitely many zeros of the original column, \(u\) spans the ray. Write \(u^\sharp(z)=u(1/\bar z)^*\) and \(A=u^\sharp u\). On the circle \(A>0\), since the entries of \(u\) have no simultaneous zero. Thus \(P=uu^\sharp/A\) as rational matrices by equality on infinitely many points. Polynomial B\'ezout gives a polynomial row \(c\) with \(cu=1\). Hence \(u^\sharp/A=cP\) is Laurent, so \(u/A\) is Laurent by reflection, and \(1/A=c(u/A)\) is Laurent. Both \(A\) and its inverse are Laurent polynomials. The units of \(\C[z,z^{-1}]\) are scalar monomials, and positivity on \(\T\) forces \(A\) to be a positive constant. Normalize \(u\) by its square root. Its constant coefficient \(u_0\) is nonzero by primitivity; if its degree is \(n\), the coefficient at frequency \(n\) in \(uu^\sharp\) is \(u_nu_0^*\ne0\). Thus \(n\le L\), proving the assertion.
\end{proof}
For any such lift introduce the two-variable overlap, defined algebraically off the torus,
\begin{equation}\label{eq:q}
 q(z,x)=\langle\psi(z),\psi(zx)\rangle
       =\sum_{j,k=0}^L(v_j^*v_k)z^{k-j}x^k
       \qquad (z,x\in\T\ \text{in the inner product}).
\end{equation}
Here \(x\) is lag and \(z\) time origin. Write \(q^\sharp(z,x)=\overline{q(1/\bar z,1/\bar x)}\), an algebraic reflection in \emph{both} variables, and \(S_q=q q^\sharp\). The latter has exponent ranges \([-2L,2L]\) in \(z\), \([-L,L]\) in \(x\). On the torus it is the physical pair probability. The normalization \(q(z,1)=1\) holds identically in \(z\). For \(0<a\le2\) and \(m=2L+1\), put
\begin{equation}\label{eq:E}
 E_L(a)=\min\left\{
 \frac{\min\{a^2/4,(16e)^{-m}\}}{2\cdot 5^m},
 \ \frac{a^2}{4}\left(\frac{a}{32L}\right)^{2L}\right\}.
\end{equation}

\begin{theorem}[Uniform control of the lifted overlaps]\label{thm:diam}
If \(\delta<E_L(a)\), then for each lag \(x\in\T\) the diameter of \(\{q(z,x):z\in\T\}\) is less than \(a\), for any normalized polynomial lift as in Lemma~\ref{lem:lift}. In particular, \(\Delta_3\ge b\) implies \(\delta\ge E_L(b/3)\) for \(0<b\le2\). For the drift of an ordered cyclic product of \(k\ge2\) overlaps the same implication holds with \(E_L(b/k)\).
\end{theorem}
An arbitrary time-dependent ket phase would invalidate a statement about a complex two-point overlap. The conclusion here concerns polynomial lifts of the specified degree; the resulting statements about cycles and autonomous distance are gauge independent.

\begin{lemma}[A circle avoiding small polynomial values]\label{lem:circle}
If \(F\) is a polynomial of degree at most \(m\) with \(F(1)=1\), some radius \(3\le r\le4\) satisfies
\(\inf_{\abs{x-1}=r}\abs{F(x)}\ge(16e)^{-m}\).
\end{lemma}
\begin{proof}
Factor \(F(1+y)=\prod_{\nu}(1-y/\zeta_\nu)\). If \(s=\abs{\zeta_\nu}>8\), the minimum modulus of the factor is at least \(1/2\) on each candidate circle. For \(0<s\le8\) the minimum is \(\abs{r-s}/s\). Its logarithm, integrated over \(3\le r\le4\), is at least \(-1-\log 2-\log 8\): the integral of \(\log\abs{r-s}\) is minimized at \(s=7/2\), by differentiating on the interval or integrating the two halves explicitly; outside the interval it is larger. Summing the integrable estimates gives an average lower bound \(-m\log(16e)\) for the log of the product of factor minima. At some radius that product is at least its asserted bound, and bounds the minimum of the product from below. The constant polynomial is immediate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:diam}]
Suppose the diameter conclusion fails, and take a lag \(x_*\) and a pair of origins at distance at least \(a\) in the overlap plane. Choose the larger-modulus member as reference origin, so its modulus is at least \(a/2\). Rotating \(v_j\mapsto z_0^jv_j\) makes that origin \(1\); the other member is still a witness relative to this reference. The residual
\[
 R(z,x)=S_q(z,x)-S_q(1,x)
\]
has modulus at most \(\delta\) on \(\T^2\).

\emph{Transporting the winding.}
Set \(F(x)=x^{L+1}S_q(1,x)\). This polynomial has degree at most \(m\), with \(F(0)=0\), \(F(1)=1\), and \(\abs{F(x_*)}\ge a^2/4\). Put \(\eta=\frac12\min\{a^2/4,(16e)^{-m}\}\) and choose the circle of Lemma~\ref{lem:circle}. We claim that \(1\) and \(x_*\) are joined by a path inside \(\abs{x}\le5\) on which \(\abs F>\eta\). Each component of the open superlevel set is unbounded: on the boundary of a bounded component \(\abs F=\eta\), contradicting the maximum modulus principle in its interior. Each component is open and path connected, so from each endpoint there is a path in the superlevel set to a point outside the chosen circle. Both endpoints are inside the circle since \(\abs{x_*-1}\le2\). Stop each path at its first encounter with the circle and connect the encounters along the circle, where \(\abs F\ge 2\eta\). The path lies in the stated disk and avoids \(0\).

For \(\abs z=1\), \(x^{L+1}R(z,x)\) is a polynomial of degree at most \(m\), bounded by \(\delta\) on \(\T\). By the maximum modulus principle it has bound \(\delta\max(1,\abs{x}^m)\) everywhere (apply the disk principle also to the reversed polynomial). On the path this is at most \(5^m\delta<\eta\). Thus \(x^{L+1}S_q(z,x)\ne0\) along the path for every \(\abs z=1\). In particular \(q(z,x)\) never vanishes on these loops. Its winding in \(z\) is constant under the path deformation, and is zero at \(x=1\) because \(q(z,1)=1\). This proves zero winding at the physical lag \(x_*\), without having crossed any real-lag zero.

\emph{Turning zero winding into a diameter bound.}
Let \(\rho=a/(32L)\le1/16\). At \(x_*\), both \(z^{2L}R(z,x_*)\) and the corresponding polynomial in \(1/z\) give, by the disk principle,
\[
 \abs{R(z,x_*)}\le\delta\rho^{-2L}
 <a^2/4\le S_q(1,x_*) \qquad(\rho\le\abs z\le\rho^{-1}).
\]
Consequently \(q(z,x_*)\) has no zero in this annulus. A nonzero Laurent polynomial with exponents between \(-L\) and \(L\) has at most \(2L\) nonzero roots, counted with multiplicity. Take each inner root \(\lambda\) as a factor \(1-\lambda/z\), and each outer root \(\lambda^{-1}\) as a factor \(1-\lambda z\). What remains is a nonzero constant and a monomial. Since \(\abs\lambda<\rho\), the displayed factors have winding zero. The monomial is therefore constant by the transported winding. Each factor on \(\T\), divided by its value at \(1\), differs from \(1\) by at most \(2\rho/(1-\rho)\). Expanding a product of factors \(1+\epsilon_j\) bounds its distance from one by \(\exp(\sum_j\abs{\epsilon_j})-1\). As \(\abs{q(1,x_*)}\le1\),
\[
 \abs{q(z,x_*)-q(1,x_*)}\le e^{4L\rho/(1-\rho)}-1
 \le e^{2a/15}-1<a .
\]
The last inequality holds on \(0<a\le2\), for instance by the chord bound for the exponential on this interval. This contradicts the original pair of origins. Finally each edge in a cyclic product is a lifted overlap at a fixed lag. Translating the times changes only its origin. Telescoping the product of \(k\) unit-disk factors bounds its change by the sum of the edge changes. Compactness gives maxima, yielding the stated contrapositives.
\end{proof}

\subsection{Why winding cannot be dropped}
There are normalized polynomial lifts for which the overlap at a nonvanishing physical lag has nonzero winding. A degree-three example starts with the row \((3,4)/5\). Put \(D(z)=\mathrm{diag}(1,z)\), and \(U(c,s)=\bigl(\begin{smallmatrix}c&s\\-\bar s&c\end{smallmatrix}\bigr)\) for real \(c\), \(c^2+\abs{s}^2=1\). Use as ket components the row
\[
 (3,4)D(z)U(3/5,4/5)D(z)U(12/13,5i/13)D(z)/5 .
\]
Its norm on \(\T\) is one. The endpoint coefficients satisfy \(v_0\perp v_3\), so the \(z^{\pm3}\) terms in \eqref{eq:q} vanish. At lag \(x=i\), direct substitution gives a quartic \(H(z)=z^2q(z,i)\) with \(H(0)H(1)\ne0\). Substitute \(z=(w-1)/(w+1)\) in \(H\) and multiply by \((w+1)^4\), obtaining \(W(w)\). The unit disk has become the right half-plane. The real polynomial \(W(w)\overline{W(\bar w)}\), after division by its positive content, has first-column signs in its Routh array
\[
  +,\ +,\ +,\ -,\ -,\ -,\ +,\ +,\ + .
\]
These signs are obtained by putting alternating polynomial coefficients in the first two rows and forming successive entries \((b_0 a_{j+1}-a_0 b_{j+1})/b_0\) from rows \(a,b\) above. No pivot or row vanishes, so there is no root on the imaginary axis. The Routh criterion now makes the two sign changes count two right-half-plane roots of the doubled polynomial, one for \(W\) by conjugation. There is no root at the missing circle point \(z=1\). Thus \(q(z,i)=H(z)/z^2\) has one interior zero and a pole of order two at zero, giving winding \(1-2=-1\), whereas \(q(z,1)=1\) has zero winding. Indeed, the pair probabilities at this same lag and origins \(z=1,-1\) differ by \(6325972992/11156640625>1/2\), by direct substitution in the displayed lift. Thus the example is outside the small-defect regime. Nonvanishing at the target lag alone does not force winding zero. Figure~\ref{fig:wind} depicts the exact example.

\begin{figure}[!htb]\centering
\includegraphics[width=.98\linewidth]{figures/02-winding.pdf}
\caption{The origin \(z=e^{it}\) makes one counterclockwise circuit at each fixed lag. At \(x=1\) its overlap is the single diamond at \(q=1\). At \(x=i\) the overlap follows the arrowed curve clockwise around zero (cross). The curve is drawn from the degree-three lift above; the winding number is certified by the exact polynomial count above, not inferred from the plotted samples.}\label{fig:wind}
\end{figure}

\section{Rounding the overlaps to one autonomous orbit}\label{sec:orbit}
\begin{theorem}\label{thm:dist}
Under the hypotheses of Theorem~\ref{thm:diam}, put \(D=L+1\). If \(\delta<E_L(a)\), then
\[
 d_{\aut}(P)\le4(1+\sqrt3)\sqrt{Da}.
\]
The comparison can be chosen on \(S\) with ket frequencies in \(\{0,\ldots,L\}\) for the convention \(e^{ijt}\). In particular \(d_{\aut}(P)\ge\tau\) forces
\(\delta\ge E_L(\tau^2/(144D))\) for \(0<\tau\le2\).
\end{theorem}
\begin{proof}
For a polynomial lift put \(V=[v_0\ \cdots\ v_L]\), \(M=V^*V\), \(D_0=\mathrm{diag}(M_{00},\ldots,M_{LL})\) and \(e_t=(1,e^{it},\ldots,e^{iLt})^T\). Here \(D_0\) records populations, with trace one by averaging the ket normalization. The complex overlap is \(e_s^* M e_t\), and its common-translation average is exactly \(e_s^*D_0e_t\), since integration eliminates the off-diagonal frequencies. The diameter bound gives
\[
 \abs{e_s^*(M-D_0)e_t}\le a \qquad (s,t\in\R).
\]
The functions \(e^{ijt}\) are orthonormal for normalized Lebesgue measure on the circle. In fact integration of the square of the left side in the two independent variables gives \(\sum_{j,k}\abs{(M-D_0)_{jk}}^2\le a^2\) by Parseval. Thus \(\norm{M-D_0}_{\op}\le a\), without a dimension factor.

Keep indices \(I=\{j:M_{jj}>2a\}\), discarding \(J=I^c\). The principal compression \(M_I\) is positive definite if \(I\ne\varnothing\), since \(M_I\ge(D_0)_I-a\mathbf{1}\). The polar factor \(U=V_I M_I^{-1/2}\) is an isometry into \(S\); let \(W=U\sqrt{(D_0)_I}\). The columns of \(W\) are orthogonal and
\[
 \norm{V_I-W}_{\op}
 \le \norm{\sqrt{M_I}-\sqrt{(D_0)_I}}_{\op}\le\sqrt a .
\]
For the latter bound, \(0\le A\le B+a\mathbf{1}\) implies
\(\sqrt A\le\sqrt{B+a\mathbf{1}}\le\sqrt B+\sqrt a\,\mathbf{1}\) by operator monotonicity of the square root and scalar functional calculus; apply this in both orders. Also \(\norm{V_J}_{\op}^2=\norm{M_J}_{\op}\le3a\). Hence
\[
 \norm{Ve_t-W(e_t)_I}\le \sqrt{a\,\abs I}+\sqrt{3a\,\abs J}
 \le(1+\sqrt3)\sqrt{Da}.
\]
For \(I\ne\varnothing\), the columns of \(W\) are nonzero and orthogonal, so \(W(e_t)_I\) has constant nonzero norm. Normalizing it increases the displayed ket error by at most a factor of two, by the reverse triangle inequality. Give its \(j\)-th column eigenvalue \(-j\), extending by zero on the orthogonal complement. This Hermitian matrix on \(S\) generates the normalized comparison ket. Passing from two unit vectors to their projectors costs at most twice the ket error in full trace norm, by expanding the difference of outer products. If \(I\) is empty then \(1=\tr D_0\le2aD\); the claimed estimate already exceeds the trivial bound \(2\), and a constant ray suffices. Finally \(4(1+\sqrt3)/12<1\), which proves the last assertion by contraposition.
\end{proof}
The construction allows \(Q_0\ne P_0\). To anchor exactly at \(P_0\), keep its Hermitian generator and evolve \(P_0\) under it. Unitary invariance and the triangle inequality enlarge its error by at most a factor of two. No uniqueness of an estimated Hamiltonian is asserted. The rounding resembles Gram alignment \cite{AJP}, but the approximants here must have one fixed frequency assignment and must fit in the original state span.

\section{Extremal rates and an exactly orthogonal lag}\label{sec:sharp}
For each bandwidth \(L\), let \(I_L(b)\) denote the infimum of \(\delta\) over all rank-one periodic projector curves of degree at most \(L\) with \(\Delta_3\ge b\). Define \(J_L(\tau)\) by replacing the latter constraint with \(d_{\aut}\ge\tau\). Finite state span is automatic, and its dimension is allowed to vary. Denote by \(I^\perp_L(b),J^\perp_L(\tau)\) the infima with the additional requirement
\[
 K(t,t+\pi/4)=0\quad\hbox{for every }t .
\]
\begin{theorem}\label{thm:sharp}
For fixed \(0<b<b_*\), each of \(I=I_L(b),I^\perp_L(b)\) satisfies, as \(L\to\infty\),
\[
 \tfrac14 L\log L-O_b(L)\le\log(1/I)\le 2L\log L+O_b(L).
\]
For fixed \(0<\tau<b_*/6\), each of \(J=J_L(\tau),J^\perp_L(\tau)\) satisfies
\[
 \tfrac14 L\log L-O_\tau(L)\le\log(1/J)\le4L\log L+O_\tau(L).
\]
\end{theorem}
\begin{proof}
Tensor the normalized optical truncation from Section~\ref{sec:opt} with the qubit \(\xi_t=(1,e^{4it})/\sqrt 2\). Its overlap is \((1+e^{4i(t-s)})/2\); its pair factor \(\cos^2(2(t-s))\) vanishes at \(t-s=\pi/4\) independent of origin. Multiplication by this stationary factor of modulus at most one cannot increase the pair defect. All times in \(T\) and \(T+\pi\) are multiples of \(\pi/2\), where the tag is the same ket. Neither complex triangle changes. The total projector degree is at most \(4N+4\). Therefore the tagged curve satisfies \eqref{eq:tail} for the pair bound and the selected triangle, as well as \eqref{eq:six}.

Choose \(N=\lfloor(L-4)/4\rfloor\) for large \(L\). The first term \(e^{-\mu}\mu^{N+1}/(N+1)!\) of the Poisson tail is a lower bound, and a geometric sum using the successive term ratios \(\le\mu/(N+2)\) bounds it from above by that first term divided by \(1-\mu/(N+2)\). Stirling's formula gives \(\log(1/p_N)=N\log N+O(N)\). For any fixed \(b<b_*\) and \(\tau<b_*/6\), the witnesses meet their respective thresholds eventually by \eqref{eq:tail}. Since the tagged family is admissible for both classes, this proves the \emph{lower} logarithmic bounds, or existence of very small pair defect.

Conversely every triple witness requires \(\delta\ge E_L(b/3)\) by Theorem~\ref{thm:diam}. For fixed \(a=b/3\), the negative logarithm of the first term in \eqref{eq:E} is \(O_b(L)\), while the second gives \(2L\log L+O_b(L)\). For the distance constraint substitute \(a=\tau^2/(144(L+1))\) from Theorem~\ref{thm:dist}. The first term again costs \(O_\tau(L)\), and the second \(4L\log L+O_\tau(L)\). These universal estimates supply the \emph{upper} logarithmic bounds. The orthogonality condition was not used in this direction.
\end{proof}

\begin{table}[!htb]
\centering\small
\caption{Truncated optical clock with the exact orthogonal-lag tag. The third column is the analytic all-times bound \(8p_N/(1-p_N)\), rounded \emph{up} to the digits shown. The last column is the absolute change of the complex triangle, \(\abs{B(T+\pi)-B(T)}\), rounded to 14 decimal places, not a supremum found by sampling.}\label{tab:n}
\begin{tabular}{@{}rrll@{}}\toprule
Cutoff \(N\)&Degree bound&Pair-defect upper bound&Selected triangle drift\\\midrule
2&12&\(1.7330\cdot10^{-2}\)&\(0.35547946199272\)\\
5&24&\(2.1906\cdot10^{-6}\)&\(0.35274189434435\)\\
9&40&\(1.6754\cdot10^{-12}\)&\(0.35274159845035\)\\
16&68&\(1.0340\cdot10^{-24}\)&\(0.35274159845006\)\\
25&104&\(3.4624\cdot10^{-42}\)&\(0.35274159845006\)\\\bottomrule
\end{tabular}
\end{table}
Figure~\ref{fig:cutoffs} shows how rapidly the two observables separate; Table~\ref{tab:n} gives the corresponding numbers.
\begin{figure}[!htb]\centering
\includegraphics[width=.98\linewidth]{figures/03-cutoffs.pdf}
\caption{Five tagged optical truncations, each with an exactly orthogonal lag. Triangles mark upper bounds \(8p_N/(1-p_N)\) on the \emph{all-times} pair defect. Circles mark the computed drift of one prescribed complex triangle, not the maximum over times. It remains near \(0.353\) while the bounds fall by about forty orders of magnitude. Only the five tabulated cutoffs are shown.}\label{fig:cutoffs}
\end{figure}

 The complex overlaps for the original triangle were evaluated in two ways: summing separately over the two occupation indices, and using the truncated exponential formula. With 100-digit arithmetic, the differences were below \(10^{-94}\) on its three edges for the listed cutoffs. The tagged and untagged triangle changes agreed within \(10^{-94}\) in these calculations. The orthogonal lag and the bound on the full supremum follow algebraically, not from reported numerical zeros.

\section{A direct estimate with a visibility floor}\label{sec:floor}
Positive visibility permits a shorter one-variable argument for the triangle observable. Unlike Theorem~\ref{thm:diam}, it does not produce an approximate ket orbit. We give the explicit estimate to separate the role of the real-lag winding obstruction from the cost of polynomial continuation.

\begin{proposition}\label{prop:floor}
Suppose \(K(s,t)\ge v>0\) for every pair and \(\Delta_3\ge b>0\), with projector bandwidth at most an integer \(L\ge1\). With \(d=3L\),
\[
 \delta\ge\frac{v^3}{3(4d+1)}\left(\frac{b}{32d}\right)^{2d}.
\]
\end{proposition}
\begin{proof}
By compactness choose a witnessing triangle at some origin, with a translate at complex distance at least \(b\). As a function of the common translation \(z=e^{ih}\), write its complex product as \(p(z)\), Laurent of degree range \([-d,d]\). Equation~\eqref{eq:mod} gives \(\abs{p(1)}^2=A\ge v^3\). Deform the three vertices continuously into one. At every stage and all common shifts, \(\abs p\ge v^{3/2}\), so the winding is that of the constant triangle, zero. On the circle \(p p^\sharp-A\) has uniform norm at most \(3\delta\) by telescoping the three pair probabilities. Each of its at most \(4d+1\) coefficients is bounded by \(3\delta\). Since \(\abs B\le1\), the witness forces \(b\le2\). Thus \(\rho=b/(32d)\le1/16\), and the annular norm on \(\rho\le\abs z\le\rho^{-1}\) is at most \(3(4d+1)\delta\rho^{-2d}\). If the asserted lower bound fails, this is strictly less than \(A\), so \(p\) has no zero in the annulus. As in Theorem~\ref{thm:diam}, the monomial exponent in the inner/outer factorization vanishes by winding, and
\(\abs{p(z)-p(1)}\le e^{4d\rho/(1-\rho)}-1\le e^{2b/15}-1<b\) on \(\T\). The last inequality follows by convexity on \([0,2]\), since \(e^{4/15}-1<2\). This contradicts the witness.
\end{proof}
For instance, fix \(v=b=1/3\). The full optical clock satisfies \(K\ge e^{-1}>1/3\) since \(\norm{\alpha}^2=1/4\) and \(\norm{\alpha(s)-\alpha(t)}^2\le1\). The untagged truncations converge in all pair probabilities uniformly and their selected drifts converge to \(b_*>1/3\). Thus for all sufficiently large \(N\) they satisfy this floor and drift. With \(N=\lfloor L/4\rfloor\), the logarithmic order \(L\log L\) already holds in that restricted class.

One can also bypass the floor in this direct proof at a greater cost. We record the estimate because it identifies the loss avoided by continuing the \emph{lag} in Theorem~\ref{thm:diam}. For each fixed \(b>0\), \(\Delta_3\ge b\) implies \(\delta\ge\exp[-C_b L^2\log L]\) for all sufficiently large \(L\). Indeed the scalar trigonometric Bernstein inequality applied to \(\langle w,P_t w\rangle\) for each unit \(w\) gives \(\norm{P'_t}_{\op}\le L\). For \(\abs u,\abs v\le 1/(10L)\), the triangle \(p(e^{ih})=B(h,h+u,h+v)\) stays within \(1/5\) of one uniformly in \(h\). Hence \(A\ge(4/5)^2\) and the winding is zero. If \(\delta=0\), exact rigidity rules out drift, so assume \(\delta>0\). Put \(\rho=[10(4d+1)\delta]^{1/(2d)}\). If \(\rho>1/(16d)\), the claimed bound follows immediately. Otherwise the same annular estimate is at most \(3/10<A\), and the normalized product estimate is at most \(8d\rho\) (use \(4d\rho/(1-\rho)\le 4/15\)). Thus
\[
 E_h(u,v)=B(h,h+u,h+v)-B(0,u,v)
\]
is bounded by \(8d\rho\) on this small square. At fixed \(h\), it is a trigonometric polynomial of degree at most \(L\) in each offset separately. Interpolate one variable at \(2L+1\) equally spaced angles in \([-1/(10L),1/(10L)]\), multiplying by \(z^L\) to obtain ordinary polynomial interpolation on \(\T\). Distinct nodes have chordal separation at least \(c/L^2\) for an absolute \(c>0\), and every numerator factor in a Lagrange basis polynomial has modulus at most two. The uniform extrapolation costs at most \(A_L=(2L+1)(2L^2/c)^{2L}\) per variable. Hence \(b\le\Delta_3\le 16d\rho A_L^2\), since any two origins can be compared via zero. Substituting the definition of \(\rho\) gives \(\log(1/\delta)\le C_b L^2\log L\). The two-variable overlap argument removes this extra factor of \(L\) and still applies when an entire real lag is orthogonal.

\section{Scope}
The exact theorem describes existence of an autonomous state trajectory, not the reconstruction of a drive from finite samples. The quantitative statement assumes a known exact degree bound on the periodic projector. The complex path is a proof device within that algebraic model; it requires no complex-time measurement. Neither an uncontrolled Fourier tail nor a mixed-state curve is covered. Bandwidth can increase at fixed dimension, for instance by taking a high-frequency qubit orbit; the extremizing constructions allow the state span to grow. The sharp result concerns the order \(L\log L\) for fixed thresholds as \(L\) tends to infinity. It neither determines a leading coefficient nor settles the optimal dependence on dimension alone. The lower and upper coefficients proved here are \(1/4\) and \(2\) for the triangle, \(1/4\) and \(4\) for orbit distance. The witness ranges in Theorem~\ref{thm:sharp} should not be extrapolated to larger fixed drifts. In particular, near-stationary pair probabilities without a quantitative bandwidth constraint can be misleading even at small mean occupation.

\section*{AI disclosure}
This contribution contains a mix of human-written and AI-generated text. Mark Gladden directed the research at EQP AI, selected the problems, substantially developed performant research and validation methods, and oversaw the work. OpenAI Astra 6.2 assisted with the mathematical work, manuscript preparation and verification of the supplied computations. The results are presented with written proofs. No human proof verification or formalization is claimed.

\end{document}